\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,fancyhdr,xcolor,booktabs}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal]{hyperref}
\definecolor{ink}{HTML}{12374A}
\definecolor{accent}{HTML}{076D69}
\definecolor{graytext}{HTML}{48616B}
\newcommand{\smallcap}[1]{{\sffamily\bfseries\color{accent}\small #1}}
\newcommand{\lead}[1]{\par\medskip\noindent{\color{ink}\sffamily\bfseries #1}\quad}
\newcommand{\pagehead}[2]{\clearpage\noindent\smallcap{#1}\par\vspace{4pt}\noindent{\sffamily\bfseries\color{ink}\LARGE #2}\par\medskip}
\newcommand{\Emit}{\operatorname{Emit}}
\newcommand{\Far}{\operatorname{Far}}

\newcommand{\one}{\mathbf{1}}
\hypersetup{pdftitle={A normal sequence beyond Boolean grammars},pdfauthor={Tuomas Peronvuo}}
\begin{document}
\smallcap{FORMAL LANGUAGES AND COMPLEXITY\hfill 26 DECEMBER 2026}
\vspace{7pt}

{\sffamily\bfseries\color{ink}\fontsize{24}{28}\selectfont
A normal sequence beyond\\Boolean grammars\par}
{\large\color{accent}Square-root discrepancy on a multitape linear bounded automaton\par}
\vspace{2pt}
{\sffamily\normalsize\color{ink}\textbf{Tuomas Peronvuo}\quad{\color{graytext}Independent Researcher}\par}
\vspace{2pt}
\textbf{Abstract.}
We construct a binary sequence which disagrees with each unary Boolean
grammar on half the lengths, with square-root error. Even a finite-state
predictor that reads finitely many grammar answers and the previous bits
has only square-root cumulative advantage. The sequence has a quasi-linear
time, sublinear work-space algorithm on a fixed number of tapes.
The key is a way to evaluate unary grammars while gradually reducing the
number of bits stored per input symbol. For each target we count only the scale of the largest smaller summand
among all successful splits.

\lead{Theorem 1.}
There is a language $D\subseteq\{a\}^+$ decided by one deterministic
\emph{multitape} linear bounded automaton in $O(n\log^{10}(n+2))$ time
and $o(n)$ work cells, excluding the input. For every Boolean grammar $G$ in
the standard strongly unique family, and every fixed arithmetic progression
$R$ of positive integers,
\[
  \#\{n\le x:n\in R,\ \one_D(a^n)\ne\one_{L(G)}(a^n)\}
      =\tfrac12|R\cap[1,x]|+O_{G,R}(\sqrt{x}).
\]
The bits $\one_D(a^n)$ form a normal binary sequence. Section 07 gives the
stronger prediction theorem. In particular no Boolean grammar defines $D$.

\lead{The problem and the machine.}
Okhotin's Problem 1 asks for a language recognizable in quadratic time
by a deterministic linear bounded automaton and inexpressible by Boolean
grammars~\cite{O7,O10}. We prove the affirmative answer in the guarded
multitape convention of Homenda~\cite[pp.~53--54]{Hom}. The tape count,
control and tape alphabets are fixed. Each tape has $n$ cells
between guards, with a separate head on each. One tape holds the input.
Steps are ordinary tape transitions. The statement in
\cite[\S1.1]{O10} does not specify the number of heads.
This paper does not establish quadratic time for a single head on one tape.

\lead{Relation to earlier work.}
Okhotin and Reitwie\ss ner~\cite{OR} gave fast unary parsing by online
convolution. The direct table costs a grammar-dependent number of bits
per letter. Howe et al.~\cite{HHKK} address sublinear space for general
strings, Problem 4. We need both resources on the same computation.
Our method recomputes earlier blocks and bounds the total information in
all suspended queues. An online sign choice then balances the predictors.

\medskip
\hrule\smallskip
{\footnotesize\color{graytext}All theorems are proved unconditionally and do not rely on computation. See Section 10 for the AI-assistance disclosure (OpenAI Astra 6.3) and computational-model scope.}
\pagehead{01\qquad REDUCTION}{The recurrence and its witnesses}
We use the binary normal form for the standard Boolean-language family
\cite{O4,OR,HHKK}. On a nonempty unary string a binary conjunct tests a split
into two nonempty parts. The optional empty word rule is for a start symbol
absent from right sides. Terminal rules affect length one. A negative conjunct
negates the answer to an entire split test. Since factors of $a^n$ are unary,
the same reduction works inside a larger alphabet.

\lead{Finite systems.}
Write $X(i)\in\{0,1\}^d$, put $X(0)=0$ as a sentinel, and prescribe $X(1)$.
A system $P$ has $r\ge1$ channels, with ordered coordinate pairs
$(b_p,c_p)$, a finite truth table $F$ and an output coordinate. A dummy
ignored channel can always be added. For $z\ge2$ set
\begin{align}
  Y_p(z)&=\bigvee_{i+j=z,\ i,j\ge1}
                \bigl(X_{b_p}(i)\wedge X_{c_p}(j)\bigr),&
  X(z)&=F\bigl(Y_1(z),\ldots,Y_r(z)\bigr). \label{rec}
\end{align}
The disjunction in \eqref{rec} is over products of bits. Each nonterminal
supplies a coordinate, each distinct binary test a channel. Rule
conjunctions, negations and alternatives give $F$. Thus it suffices to
diagonalize over all finite tables, without deciding a semantic condition on
arbitrary grammars. This larger enumeration has only total recurrences.

\lead{A statistic used in the proof.}
For each channel at length $z$, let
\[
 h_p(z)=\max\{\min(i,j): i+j=z,\ X_{b_p}(i)X_{c_p}(j)=1\},
 \qquad \max\varnothing=0.
\]
Then $h_p(z)\ge D$ is exactly the assertion that some witness has both
summands at least $D$ for $D\ge1$. The machine will never have to tabulate $h$.

Fix integers $K\ge2$, $L\ge1$, and $H=KL$. We use the blocks
$I_b=[bL,(b+1)L)$ of integer indices, starting with the sentinel.
The following table partitions \emph{witnesses}. A target may have several kinds.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Smaller summand & When evaluated & What is retained \\
\midrule
$1\le\min(i,j)<L$ & At the target & Local answers only \\
$L\le\min(i,j)<H$ & At a source block & Hits surviving a test at $2H$ \\
$H\le\min(i,j)$ & At the target & Local answers only \\
\bottomrule
\end{tabular}
\end{center}

\lead{Why the two thresholds differ.}
At a source $i$ we can propose a target $z=i+j$ with $L\le j<H$.
Every witness there with smaller summand at least $2H$ has both indices
at most $z-2H<i-H$. It can be checked by going back a full $H$.
Any hit suppressed this way will be caught at the target, whose test only
requires $H$. This extra gap makes recomputation affordable in space.

\pagehead{02\qquad TAPE PRIMITIVES}{Computing a block from its past}
Write $\ell(m)=\lceil\log_2(m+2)\rceil$. Constants carrying a subscript
$P$ may depend on the fixed finite table. Tape counts never depend on $P$.
Store a vector sequence as records in order, and make sequential passes for
the requisite coordinates. The same program can interpret a table stored on
a separate tape, rewinding that table whenever needed.

\lead{Lemma 2.}
Two bit vectors of length at most $m$ have their full Boolean
convolution computable on a fixed number of tapes in $O(m\ell(m)^7)$ time
and $O(m)$ bits. The output is the support of the ordinary convolution.

\textit{Proof.}
For large $m$ split each operand into chunks of length at most
$\lceil m/\ell(m)^3\rceil$. For each of $O(\ell(m)^6)$ pairs, put each
bit in a digit of base $2^{\ell(m)}$. Every coefficient is at most $m$,
strictly below this base. Multiply the packed integers and threshold each
digit at one, then OR the resulting segment into its offset in the output.
The integers have $O(m/\ell(m)^2)$ bits. The multitape multiplication
theorem~\cite{HvH} takes $O(m/\ell(m))$ steps for them and therefore
visits only $O(m)$ cells. A full input or output scan, repositioning,
packing and clearing scratch cost at most $O(m\ell(m))$ per pair, even
with binary indices. All pairs reuse the same scratch. Bounded $m$ can
be handled directly.\hfill$\square$

\lead{Lemma 3.}
A prefix $X[0,m)$ can be built in $O_P(m\ell(m)^8)$ time and $O_P(m)$ bits.
A block $I_b$ with $b\ge K$ has the same bounds with $m=L$ if given
the preceding block, the first $L$ entries and the channel answers for
all splits with both indices at least $L$.

\textit{Proof.}
For the latter claim, a short summand in $[1,L)$ has its partner in
$I_{b-1}$ or $I_b$. Supply contributions from $I_{b-1}$ in both orders by
Lemma 2. Inside $I_b$ the remaining dependence is causal. Given a subinterval
of size $s$, solve its left half first. Convolve those newly known entries
against the known lags $1,\ldots,s-1$ in both orders. Add only the answers
in the right half, then solve that half. At a singleton apply $F$.
Each internal dependency from a position to a later position is processed
at the unique node separating them into left and right children.

For a prefix start with indices zero and one. Given $[0,h)$, form
$[h,\min(2h,m))$. Both indices cannot be at least $h$. Convolve the known
prefix with itself for the old pairs and apply the same causal recursion
for the pairs with one new index. Double until done. Use the prescribed
initial values for very short prefixes.

Use a tape with its head returned to the beginning of the lag array
after each operation, reading only its first $s$ entries at a node of
size $s$. Store saved intervals as a stack. Copy a child to the top,
return its result there, and reassemble its parent by sequential scans.
Node-local arrays on a path have geometrically decreasing sizes. Halving
and address counters use $O(\ell(m)^2)$ extra bits, also $O(m)$.
At each depth the sum of node sizes is at most $m$. Applying Lemma 2
and summing over depths, then over doubling rounds, proves the bounds.
\hfill$\square$

\pagehead{03\qquad RECOMPUTATION}{An exact schedule with delayed hits}
\lead{Block routine.}
For input length $n$ set $T=\lfloor n/L\rfloor$, with $H\le n$.
We may compute through the end of $I_T$, below $2n$.
Compute $X[0,H)$ once by Lemma 3 and share it read-only.
$\Emit(t)$ returns the full block $I_t$. For $t<K$ read the shared
prefix. Otherwise scan $b=0,\ldots,t$ in order, keeping the previous block.
The top call is $\Emit(T)$. Each call has a private queue indexed by
future target blocks. Empty slots read as zero.

\lead{A subroutine for older pairs.}
For $D\in\{K,2K\}$ let $\Far(c,D)$ return the masks on $I_c$
from all pairs of block indices $i,j\ge D$ with
\[
                   i+j\in\{c-1,c\}.
\]
Obtain the two blocks by sequential calls to $\Emit$, convolve them
in the indicated order, restrict to $I_c$ and OR over pairs. A sum of
two offsets in $[0,L)$ carries by at most one block. The test is therefore
exactly $h_p(z)\ge DL$. An empty collection gives the all-zero mask.

\lead{At block $b$ perform the following steps.}
\begin{enumerate}
\setlength{\itemsep}{3pt}\setlength{\topsep}{1pt}
\item Remove the queue mask for $b$. For $b<K$ take the block directly from
the prefix. Otherwise OR this mask with $\Far(b,K)$ and use Lemma 3 to
finish the block. If $b=t$, return the block.
\item For $b\ge1$ process one target block $c$ at a time, from $b+1$ to
$\min(t,b+K)$. Convolve the current block against each prefix block
$j\in[1,K)$ with $b+j\in\{c-1,c\}$, in both orders. Restrict to
$I_c$ and OR to form a temporary mask $M$.
\item Before storing any new hits, set
\[
             Q_c\gets Q_c\ \lor\ \bigl(M\land\neg\Far(c,2K)\bigr).
\]
The complement is bitwise on the raw channels. A zero $M$ needs no call.
Retain the current block as the previous block for the next iteration.
\end{enumerate}

\lead{Why a full block of retreat matters.}
Take $L=3$, $K=2$ and $H=6$. The pair $11+5$ proposes target $16$
from block $3$. Testing the future target at threshold $H$ would
allow $10+6$, which requests block $3$ again. At threshold $2H$ there
is no admissible pair at $16$. The pending hit is retained. The ordinary
target test can safely inspect $10+6$ later, when the scan is at block $5$.

\pagehead{04\qquad CORRECTNESS}{Which events can occupy storage?}
\lead{Lemma 4.}
Every completed call returns the true block. Every set bit in a saved
queue satisfies $L\le h_p(z)<2H$. On any active recursion path the same
pair $(p,z)$ occurs in at most two saved queues.

\textit{Proof.}
During the scan at $b$, a call from $\Far(b,K)$ requests indices at most
$b-K$. At a future target $c\le b+K$, a call from $\Far(c,2K)$
requests indices at most $c-2K\le b-K$. Thus each child has strictly
smaller request index than the parent. Its own scan, including any
suspended point, is at most $b-K$. This proves termination and permits
induction on the request, followed by induction on the scan within a call.

Assume all previously computed source blocks and the recursive replies
are correct. A saved hit has an actual witness with both summands at least
$L$, one below $H$. The suppression test excludes every hit with
$h_p(z)\ge 2H$. For completeness at a target outside the prefix, any
witness with smaller summand below $L$ is handled locally. A witness with
both summands at least $H$ is found by $\Far(b,K)$. Otherwise a remaining
witness has a smaller summand in $[L,H)$. The block containing the larger
summand was processed earlier, at least one and at most $K$ blocks ago.
Its scan considered the witness in the required order. If the hit was
suppressed, an even larger split already guarantees the target test.
All operations before $F$ are Boolean ORs on genuine witnesses. Duplicate
hits are harmless. This proves equality of all raw masks before negation
or any other truth-table operation.

At scan position $b$ a saved queue is supported on block numbers in
$[b,b+K]$. Positions down the active path decrease by at least $K$ per
level. Three such windows cannot share a block. Within each window each
entry is a bit, so a particular pair has at most two copies.\hfill$\square$

\lead{Sparse queues.}
Let
\[
    E_L=\{(p,z):1\le p\le r,\ 1\le z<2n,\ L\le h_p(z)<2KL\}.
\]
Use groups of $q$ bits in each $rL$-bit mask, padding the last group.
Write one flag for each group followed by all $q$ bits only for a
nonempty group. A mask with $s$ hits costs at most
$\lceil rL/q\rceil+qs$ bits. Concatenated masks can be scanned with
counters. Decode and update one target mask at a time. No unfiltered
queue is ever materialized. An update can stream a replacement while
retaining the old encoding, at most doubling the storage estimate.

The multiplicity bound charges the occupied payload across the entire
active path to $2q|E_L|$ before any such constant factor. In particular,
a concentration of events in a small set of lengths does not invalidate
this estimate.

\pagehead{05\qquad THE SPACE ESTIMATE}{Finding a good scale without an oracle}
Use an integer parameter $u\ge2$ and set $K=q=u$, $J=u^2$. Choose
\[
 B_j=u^2(4u)^j,\qquad L_j=\lfloor n/B_j\rfloor
 \quad(0\le j<J),\qquad W=B_{J-1}.
\]
Assume $n\ge2W$. Hence $1\le L_j$, $H_j=K L_j\le n/u$,
and $n/L_j\le2W$. Consecutive scales satisfy
$L_j\ge4uL_{j+1}$. The intervals $[L_j,2K L_j)$ are disjoint.
The same underlying recurrence is used at every scale. Consequently
\[
        \sum_{j=0}^{J-1}|E_{L_j}|\le 2rn,\qquad
        \min_{j<J}|E_{L_j}|\le 2rn/u^2.                 \tag{2}
\]
Each channel and length contributes at most once, even when the channel
has many witnesses at unrelated scales.

\lead{Lemma 5.}
For each fixed $P$ at least one of the trials uses at most
\[
                  O_P(n/u+W^3\ell(n)^2)                 \tag{3}
\]
bits on the stated multitape implementation.

\textit{Proof.}
Take a scale attaining the minimum in (2), and write $L=L_j$,
$H=KL$, $T=\lfloor n/L\rfloor$. The active path has at most
$A=1+\lfloor T/K\rfloor$ frames. Each one needs a constant number
of uncompressed blocks at any time. These include the previous block,
a temporary target mask, a saved first operand while computing the second
and a partial OR. The saved first operand is reused for each successive
pair. Lemmas 2 and 3 need $O_P(L)$ additional local memory for a block.
The global prefix costs $O_P(H)$ even during construction. Altogether
\[
                  H+A L\le n/u+L+n/K\le 3n/u.
\]
There are at most $A(K+1)$ queue slots. Up to constant factors Lemma 4
bounds the combined queue size by
\[
 A(K+1)\left\lceil\frac{rL}{q}\right\rceil+2q|E_L|
       =O_P(n/u+W).
\]
Indeed $A(K+1)L=O(n)$ and $q=u$. Pointers, counters, loop indices,
segment boundaries and stack descriptions fit comfortably in
$O_P(W^3\ell(n)^2)$ bits. A fixed number of tapes suffice. Serialize
all suspended frames, use a separate tape for the shared prefix, and pop
or push a frame by a sequential copy. During rearrangement keeping the
old and new versions costs a constant factor. The live convolution and
interval routines use their own fixed scratch tapes. These observations
give (3).\hfill$\square$

Trials are deterministic. Reject a trial if it would exceed a work
guard, erase its storage and try the next scale. A completed trial
already has the exact answer by Lemma 4. No knowledge of the minimizing
scale, or of any future witness, is required.

\pagehead{06\qquad UNIFORMITY}{One machine for all finite systems}
Use $u=\lfloor\sqrt[3]{\ell(\ell(\ell(n)))}\rfloor$ for sufficiently
large $n$. Small lengths, including $u<2$ or $n<2W$, can be rejected.
All parameters can be calculated by integer arithmetic. Write $v=\log\log n$
for the following asymptotic estimates. Then
\[
  u\to\infty,\qquad \log W=O(u^2\log u)=o(\log v),\qquad
  W=v^{o(1)},\qquad (W+2)^{O(W)}=(\log n)^{o(1)}.       \tag{4}
\]

\lead{Time bound.}
For fixed $P$ the routine for one requested block has $O(W)$ scan
positions. At each position it visits $O(W)$ target blocks, each with
$O(W)$ ordered pairs for an older-pair test. Each pair takes at most
two recursive calls. Thus each frame, excluding children, performs
$O((W+2)^4)$ block operations or calls. Depth is at most $2W+1$.
Including all trials, the number of such operations, counting repeated
computations separately, is $(W+2)^{O(W)}$.

To bound tape motion even in an unsuccessful trial, the uncompressed
queues would have $O_P(n)$ bits in total because $A(K+1)L=O(n)$.
An encoded group has length at most $1+q$. Full scans, copies and
repositioning between block operations therefore cost
$O_P(n\ell(n)^2)$ per operation for large $n$. In the local recursion
of Lemma 3 only the current subinterval and the initial segment of the
lag tape are scanned. No global scan takes place at each singleton.
The table is fixed in this estimate, so interpreting it per record costs
a constant depending on $P$. The total time, including prefix builds,
is at most
\[
          O_P\bigl(n\ell(n)^8(W+2)^{O(W)}\bigr)
             = O_P\bigl(n\ell(n)^{8+o(1)}\bigr).          \tag{5}
\]

\lead{A streaming consequence.}
During $\Emit(T)$, copy the output coordinate from each top-level block in
order, dropping the sentinel and any padding beyond $n$. Inner calls do
not emit to this stream. On a failed trial discard all tentative output.
For fixed $P$ this streams the true prefix for all sufficiently large $n$.
Section 08 specifies the bounded buffer that receives a selected portion
of that stream, including how to discard it on failure.

\lead{Uniformity of the constants.}
Only eventual success for each fixed recurrence is needed. A table newly
included at a given length might take longer than the budget or require
more space. The interpreter then returns the specified fallback for that
probe. In particular there is no assumption of a uniform threshold after
which every grammar currently being tested succeeds.

\pagehead{07\qquad PREDICTION}{Balancing the guesses of finite machines}
Let $s_n=2\one_D(a^n)-1$. A probe is the output bit of one fixed
system $P$ at length $\alpha n+\beta$, with fixed integers $\alpha\ge1$
and $\beta\ge0$. At round $n$ a finite-state predictor reads the
current answers to a fixed finite list of probes. From these and its state
it chooses $p(n)\in\{-1,0,1\}$. Only then is $s_n$ revealed. The predictor
updates its state from its old state, the answers and $s_n$. Zero permits
abstention. Include every possible initial state in the enumeration.

\lead{Theorem 6.}
The machine of Theorem 1 can be chosen so that for every such predictor,
\[
                      \left|\sum_{n\le x}p(n)s_n\right|=O_p(\sqrt{x}).
                                                               \tag{6}
\]
Here the implicit constant can depend on the complete fixed predictor.
The signals need no statistical or independence assumptions.

\lead{Construction.}
Use the same construction at every length $m$ in a dyadic interval
$[N,2N)$, $N$ a power of two. Take $u$ from Section 06 at $N$ and
$k=\lfloor u^{1/4}\rfloor$. Use the first $k$ codes $e=0,\ldots,k-1$
in a fixed effective enumeration. For example, take binary words in
length-lexicographic order, encode integers by $1^j0$, use explicit
lists of probes with system tables and explicit state, action and update
tables in lexicographic order. Include all initial states by coding that
index too. Invalid descriptions always abstain. Tables have explicit lengths
and can be checked against the code length before expanding anything.
Each of these codes has length at most $k$ and describes at most $k$ probes with
parameters at most $k$.

Restart the predictors and set $C_e=0$ at the start of each dyadic
interval. The probe procedure on the next page depends only on $N$ and
the code, and succeeds for every fixed code eventually. For each round,
use the predictions $p_e$ to choose a sign $s$ satisfying
\[
              s\sum_{e<k}2^{-e-1} C_e p_e\le0
              \quad\text{(choose $+1$ on a tie)},\qquad C_e\gets C_e+s p_e .
\]
With $\Phi=\sum_{e<k}2^{-e-1}C_e^2$ the increment obeys
\[
              \Delta\Phi=2s\sum_{e<k}2^{-e-1} C_e p_e
                         +\sum_{e<k}2^{-e-1}p_e^2\le1,
\]
where the $C_e$ on the right precede the update. Thus after any $t$
rounds in the interval, $|C_e|\le 2^{(e+1)/2}\sqrt t$.
Multiplication of the decision expression by $2^k$ makes it an exact
integer computation.

\pagehead{08\qquad IMPLEMENTATION}{Delivering the probe streams}
\lead{One bit per input length.}
On $a^m$, find $N=2^{\lfloor\log_2 m\rfloor}$. All partitions,
guards, clock lengths and tie choices use $N$ and are independent of
where $m$ lies inside the interval. Generate the same interval on every
one of its inputs and extract sign $s_m$. Use a fixed convention for
finitely many short intervals, for example all signs $+1$ below a fixed
initial power of two. The input can be scanned and counted with
$O(\log(m+2))$ extra bits. Thereafter the work uses only the stored
integers and guarded tapes.

\lead{Batches.}
Split $[N,2N)$ into consecutive batches of at most $\lfloor N/u\rfloor$
rounds, so there are at most $2u+1$ batches. For each batch call each
probe separately. For a probe with parameters $\alpha,\beta$, set
$n'=\alpha(2N-1)+\beta$ and run Sections 01--06 at length $n'$.
From the top-level scan retain just the bits indexed by $\alpha n+\beta$
for rounds $n$ of this batch. Selection is a sequential pass with binary
counters. Keep one provisional column and discard it if a trial fails.
If no trial succeeds within the probe budget, supply a column of zeros.
This convention keeps the construction total even for newly admitted codes.

Use the same $u$ computed at $N$ throughout. Each probe receives
$N\ell(N)^9$ simulated transitions for the entire search, and at most
$\lfloor N/\lfloor\sqrt{u}\rfloor\rfloor$ cells on each scratch tape.
All tapes are reused between probes. For each \emph{fixed} probe,
$n'=\Theta(N)$, so (3) is $o(N/\sqrt{u})$ and (5) is
$o(N\ell(N)^9)$. The extra scan and counters fit as well.
Hence eventually every batch for that probe succeeds. This assertion
does not require simultaneous success for the growing list of codes.

\lead{Tape motion and storage.}
At most $k^2$ columns of length $N/u$ occupy $O(N/\sqrt{u})$ bits.
To append a column, stream the previous rows and the new column onto
a second tape, inserting one bit per row. Swap tapes and repeat.
Reading predictions now takes a single sequential pass over the rows.
The counters, code tables and weighted sums use $\mathrm{poly}(k,\ell(N))$
bits. Decoding the explicit bounded tables, row assembly, state updates
and integer additions take $O(N(k+1)^6\ell(N)^3)$ steps by sequential
scans. In particular one need not store an address per column entry.

There are $O(uk^2)$ probe calls, including any that time out. Their
total clocked cost is $O(uk^2 N\ell(N)^9)=O(N\ell(N)^{10})$.
A dedicated binary countdown tape costs amortized constant time per
simulated step by summing borrow lengths. Resetting scratch after an
aborted call costs $O(N)$ per tape. All work regions are $o(N)$ and
fit between the guards for sufficiently large $N$. The finite control
can handle the exceptional short lengths.

\pagehead{09\qquad CONSEQUENCES}{From prediction to normality}
\lead{Completion of Theorem 6.}
Consider an actual predictor running continuously from round one.
For each of its finitely many possible initial states there is a fixed
code. Eventually all these codes are included, and all their probes are
correct throughout each dyadic interval. At the start of such an interval
choose the code whose initial state is the actual incoming state.
Induction on rounds shows that its predictions agree throughout the
interval with those of the continuously running predictor. The maximum
of the finitely many constants $2^{(e+1)/2}$ bounds the factor for every
such choice. Section 07 applies also to the last incomplete interval.
Summing the geometric series of square roots of dyadic lengths, with
the initial exceptions absorbed in the constant, proves (6).\hfill$\square$

\lead{Disagreement on every progression.}
A predictor can track membership in a fixed arithmetic progression,
including any initial delay, and abstain off it. On it, predict the
sign of the grammar answer. Then $s_np(n)$ is $+1$ for agreement and
$-1$ for disagreement on the progression. Equation (6) proves Theorem 1's
count, which rules out even eventual equality there.

\lead{Normality under selection.}
Take any finite-state selection rule using probes and previous bits
which chooses whether to retain a bit before seeing it. Let $M(x)$ be
its number of selections through time $x$. For every fixed binary
word $w$ of length $j$, the number of overlapping occurrences among
these $M(x)$ selected bits satisfies
\[
                  N_w(x)=2^{-j}M(x)+O_{w,\mathrm{rule}}(\sqrt{x}).
\]
For $j=1$ predict $+1$ when selecting and zero otherwise. For the
induction step, write $w=vb$. Predict $+1$ on a selected round only if
the previous $|v|$ selected bits are $v$, and abstain otherwise. This
uses finite memory. The number of such rounds is $N_v(x)+O(1)$ because
only the last occurrence might have no successor. The signed difference
of the two successor counts is $O(\sqrt{x})$ by (6). This proves the
formula by induction. Positive lower selection density gives normality
of the selected sequence. Taking every round proves ordinary normality.

\lead{Fixed word encodings.}
The probes also cover questions $uv^nw\in L(G)$ for fixed words
$u,v,w$, $v$ nonempty. Use a labeled path for $u$, a simple directed
cycle for $v$ at its end and an outgoing path for $w$, with fresh vertices
away from the junction. For any ordered vertices and length there is at
most one walk, since the length fixes the number of full turns. Store
bits for walk existence and for each nonterminal on each pair of vertices.
At length one use the edge labels. At larger lengths OR the split tests
over intermediate vertices, then apply the grammar rules, gating by walk
existence after negation. This is a finite system of (1). Its endpoint
bit at length $|v|n+|u|+|w|$ is the required answer.

\pagehead{10\qquad VERIFICATION}{Proof audit and references}
\begingroup\setlength{\parskip}{3.2pt}\small
\lead{Points checked on a second pass.}
In particular the suppression threshold is $2H$ even though the retrieval
threshold is $H$. Replacing $2H$ by $H$ can make a recursive request
return to the current source block. The test is applied to individual
positive split predicates before any truth table is evaluated. Storage
is charged to pairs $(p,z)$ after deduplication, including simultaneous
copies on the active path. The endpoint $2n$ in (2) permits all padded
last blocks to be compared on one common length range. The estimate
counts the stored first operand while the second is recomputed. The
clock is uniform over descriptions and need only allow success eventually
for each fixed index.

\lead{Computational model scope.}
The proof uses independent heads for sequential block access, fast
multiplication, and the clock in the guarded multitape linear bounded
automaton convention~\cite{Hom}. Equivalence of automata as language
recognizers does not transfer the time bound to a single head on one tape,
which remains open.

\lead{AI-Assistance Disclosure.}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.

\lead{Finite replay.}
The companion script \texttt{check.py} compares the block routine against
direct split enumeration. It exercises all four initial states and all
$4^4$ truth tables for one fixed two-coordinate, two-channel wiring, plus
random and structured cases. It checks every raw channel in each computed
non-prefix block, recursive request indices, queue coding and the band
condition. Its separate packed-product test includes power-of-two
coefficient bounds. The script \texttt{scale.py} checks the rounded bands and the example on
page 4. The script \texttt{balance.py} checks the weighted sums and the match
between restarted and continuous predictors. The code uses Python objects
and a reference recurrence for assertions. It does not implement a tape machine or
measure its asymptotic resource bounds. The proof of those bounds is
in Sections 02--08.

{\footnotesize
\renewcommand{\refname}{\sffamily\large\color{ink}References}
}\endgroup
\end{document}